\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\else
\usepackage{fontspec}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor,tikz,fancyhdr,titlesec}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{HTML}{142F43}
\definecolor{teal}{HTML}{00665E}
\definecolor{muted}{HTML}{53697A}
\definecolor{copper}{HTML}{9D491F}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdftitle={Divisibility of transversal counts in elementary abelian 2-groups},
  pdfauthor={Kiwon Choi},
  pdfsubject={An answer to Question 2 of Davis, Jedwab, Wanless and Wiebe},
  pdfkeywords={Latin squares, transversals, complete mappings, 2-plexes, divisibility}}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\thesection}{0.7em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{teal}}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .3ex}{1.3ex}
\titlespacing*{\subsection}{0pt}{2ex plus .4ex}{1ex}
\newtheoremstyle{prop}{8pt}{8pt}{\itshape}{}{\sffamily\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{prop}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prp}[thm]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\vv}{\nu_2}
\newcommand{\N}{N_{\lambda}}
\newcommand{\caseof}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\pg}[1]{\clearpage\section{#1}}
\DeclareMathOperator{\lcm}{lcm}
\begin{document}
\thispagestyle{opening}
\noindent{\sffamily\bfseries\small\color{teal}ENUMERATIVE COMBINATORICS\quad / \quad VERSION 2
\hfill 28 DECEMBER 2026}\par
\vspace{3pt}
\noindent{\color{teal}\rule{\linewidth}{1.3pt}}\par\vspace{9pt}
\noindent{\sffamily\bfseries\fontsize{22}{25}\selectfont\color{ink}
Divisibility of transversal counts in\\
elementary abelian 2-groups\par}
\medskip
\noindent{\sffamily\color{teal}Contributed by Kiwon Choi}\par
\medskip
\noindent\textbf{Abstract.}
We study transversals in the addition table of an elementary abelian
2-group of order \(2^{d+1}\). Davis, Jedwab, Wanless and Wiebe asked
whether their divisibility bound could be strengthened. We raise the
guaranteed exponent of two from \(2^d+d\) to \(2^d+d(d+1)/2\) and
obtain the odd factor \((2^e-1)^{d/e}\) for each divisor \(e\) of \(d\).
Both conclusions hold separately for each cycle type of the projected
2-plex. To handle disconnected 2-plexes, we decompose them into closed
blocks, count the ways to fill the resulting regions independently and
bound the symmetries of the remaining data. At order 32 the guaranteed
divisor increases from \(2^{20}\cdot15\) to \(2^{26}\cdot45\).

\section{The question and the result}
Let \(d\ge1\), \(q=2^d\) and \(V=\F_2^d\). Let \(T_{d+1}\) count
transversals of the addition table of \(\F_2\times V\).
A transversal selects one cell in each row and uses every column
and symbol once. Equivalently, it is a permutation \(\pi\) of this group
for which \(x\mapsto x+\pi(x)\) is also a permutation.
Such a permutation is called a complete mapping.

McKay, McLeod and Wanless \cite[\S3]{mmw} observed that the
transversal count of each 2-group of order \(n\le16\) is divisible
by \(2^{n-1}\), and asked whether this holds for general \(n\).
Wanless \cite[\S4]{wan} returned to the question in his survey.
At order 32, a computation for the elementary abelian group gave
the predicted factor \(2^{31}\) separately in every contributing
cycle type \cite[Table~1]{djww}.

Davis, Jedwab, Wanless and Wiebe (DJWW) \cite[Cor.~8.3]{djww}
proved \(2^{q+d}(q-1)\mid T_{d+1}\) and asked in
\cite[\S9, Question~2]{djww} whether this can be strengthened.
We answer affirmatively for every \(d\ge2\). Put
\[
 b(d)=\binom d2,\qquad f(d)=d+b(d)=\binom{d+1}{2},\qquad
 O_d=\lcm_{e\mid d}\bigl\{(2^e-1)^{d/e}\bigr\}.
\]
\begin{thm}\label{thm:main}
For every \(d\ge1\), with \(E_d=2^d+f(d)\),
\[
 \boxed{\displaystyle 2^{E_d}O_d\ \mid\ T_{d+1}.}
\]
The same divisor applies to every term of the cycle-type
expansion \eqref{eq:lift}.
\end{thm}
Taking \(e=d\) recovers \(q-1\). The additional power of two is
\(2^{\binom d2}\). For \(d=1\) the count is eight.
The short proof in Section~\ref{sec:mark} already gives a strict
gain for \(d\ge2\).

The main question in the proof is why disconnected types retain the
full exponent obtained for connected ones. Sections~\ref{sec:power}--\ref{sec:global}
prove this without enumeration. Sections~\ref{sec:odd}--\ref{sec:comparison}
supply the odd factors. Section~\ref{sec:checks} gives numerical checks
and compares the two versions.

\pg{Quotient cells and binary choices}\label{sec:lift}
Write a cell of the quotient table as \((x,y,z)\) with \(z=x+y\) in \(V\).
Deleting the first bit in each role of a transversal produces a
\emph{2-plex} \(D\), a set using each label twice in each role. Indeed, two
cells projecting to the same triple would have opposite row bits and
opposite column bits, hence identical symbol bits, which is impossible.

Join the two cells with each common row, column or symbol, colouring
the edge by its role. Each vertex has one neighbour of each colour.
A connected component with \(2m\) cells uses \(m\) distinct labels in
each role, with \(m\ge2\). Following DJWW, call the multiset
\(\lambda=\{2m_1,\ldots,2m_k\}\) the \emph{cycle type}.
Thus \(\sum_i m_i=q\). Put \(\N=\#\{D:\text{type}(D)=\lambda\}\)
and call the type \emph{admissible} if every \(m_i\) is even.

\begin{prp}[DJWW, Corollary 5.7 \cite{djww}]\label{prp:lift}
A 2-plex of admissible type has \(2^{q+k}\) transversal lifts.
Every other type has none. In particular
\begin{equation}\label{eq:lift}
 T_{d+1}=\sum_{\lambda\ \mathrm{admissible}}2^{q+k}\N .
\end{equation}
\end{prp}
\begin{proof}
We give a derivation of the lift formula by independent switches.
Each vertex needs bits
\((a,b,c)\) with \(a+b+c=0\). Bits for each role must differ across
the corresponding edge. Choose opposite row bits \(a\) on each row
edge. Each cell now has two options for the pair \((b,c)=(b,a+b)\).
Each option uses a lifted column \((b,y)\) and a lifted symbol
\((c,z)\). All these resources must be covered exactly once.

Deleting the row edges leaves \(h\) alternating column-symbol cycles.
On a column edge the column bit flips. On a symbol edge from \(i\)
to \(j\) it changes by \(1+a_i+a_j\). The cycle closes precisely when
the sum of its row bits is zero, as its length is even. In a consistent
assignment these cycles are the independent switch blocks. Changing
one column bit forces the entire cycle to change. There are \(2^h\)
assignments of column and symbol bits.

Contract the \(h\) cycles and restore the \(q\) row edges. Reversing
the row choice on one edge toggles the parities at its ends. A loop
has no effect. The incidence map over \(\F_2\) has rank \(h-k\),
since a spanning forest generates all vectors of even sum on each
component. The parity sum on component \(i\) is \(m_i\bmod2\), one
per row edge. Thus exactly the admissible types allow consistent row
choices, in number \(2^{q-h+k}\). Multiplying by \(2^h\) proves the result.
\end{proof}

\begin{center}
\begin{minipage}{.39\linewidth}
\centering
\begin{tikzpicture}[x=1.15cm,y=1.45cm, every node/.style={font=\small\sffamily}]
\coordinate (a) at (0,1.35); \coordinate (b) at (2.8,1.35);
\coordinate (c) at (2.8,0); \coordinate (d) at (0,0);
\draw[muted,dashed,thick] (a)--(c) (b)--(d);
\draw[teal,very thick] (a)--(b) (d)--(c);
\draw[copper,very thick] (a)--(d) (b)--(c);
\foreach \p/\lab/\pos in {a/000/left,b/101/right,c/011/right,d/110/left}{
  \fill[ink] (\p) circle (2.15pt);
  \node[\pos,ink] at (\p) {\lab};}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.58\linewidth}
\small\noindent\textbf{Figure 1.} For \(q=2\), the four triples form
one component. Removing the dashed row edges leaves one cycle of
horizontal column edges and vertical symbol edges.
Here \(h=k=1\), so the four row orientations each give two lifts.
\end{minipage}
\end{center}

\caseof{Two decompositions}
The \(h\) cycles describe choices after the row bits have been fixed.
Restoring the row edges can join several such cycles into one of the
\(k\) original components. It is \(k\) that appears in the lift
exponent and in the estimates that follow.

\caseof{Direct check}
At order \(n=2q\), label vectors by binary integers. Translate columns
to set \(\pi(0)=0\). Then \(\pi(1)\notin\{0,1\}\). Simultaneous linear
changes of basis fixing \(1\) act transitively on the \(n-2\) choices
for \(\pi(1)\). Set \(\pi(1)=2\), count row by row tracking used columns
and symbols, and multiply by \(n(n-2)\). This recovers the totals in
\eqref{eq:lift} at orders 4, 8 and 16, namely \(8\), \(384\) and \(244\,744\,192\).

\pg{A marked cell fixes its component}\label{sec:mark}
For a fixed cycle type, we estimate \(\N\) by marking a cell
and bounding the stabilizer of the resulting pair.

Consider the group of transformations
\begin{equation}\label{eq:affine}
 (x,y,z)\longmapsto(Ax+a,Ay+b,Az+a+b),
 \qquad A\in\GL(d,2),\quad a,b\in V .
\end{equation}
It preserves the relation \(x+y=z\) and all three edge colours. For a
component \(C\) with a cell \((x_0,y_0,z_0)\) put
\[
 U_C=\langle x-x_0,\,y-y_0:(x,y,z)\in C\rangle\le V,
 \qquad t_C=\dim U_C .
\]
Changing the base cell leaves \(U_C\) unchanged. The action in
\eqref{eq:affine} takes \(U_C\) to \(AU_C\).

\begin{lem}[Marked cells]\label{lem:mark}
Let an invariant family of \(N\) 2-plexes have exactly \(M>0\)
eligible cells per member, with eligibility preserved by the group.
If \(t_C\ge t\) for every component containing an eligible cell, then
\[
 q^2\prod_{i=0}^{t-1}(q-2^i)\ \mid\ MN.
\]
\end{lem}
\begin{proof}
Mark one eligible cell. The stabilizer of this marked 2-plex fixes
the unique neighbour
of each colour. Propagating along paths fixes the entire component
pointwise. Once \(A\) is known, fixing the marked cell determines
\(a\) and \(b\), and fixing its component forces \(A\) to fix
\(U_C\) pointwise.

Thus the stabilizer embeds, via the linear part, into the pointwise
stabilizer of an independent \(t\)-tuple in \(\GL(d,2)\). The latter
subgroup has index \(\prod_{i=0}^{t-1}(q-2^i)\), the number of ordered
independent \(t\)-tuples. The affine group has order \(q^2|\GL(d,2)|\).
Each orbit of marked objects therefore has size divisible by the
displayed integer. Sum the orbit sizes.
\end{proof}

Write \(\vv(n)\) for the exponent of two in \(n\), with
\(\vv(0)=+\infty\). Marking all \(2q\) cells with \(t=1\) gives
\((q/2)(q-1)\mid\N\), the field case of \cite[Thm.~8.1]{djww}.
If a size \(2m\) occurs \(c\) times, mark any cell in such a component.
The \(m\) row labels alone give \(t_C\ge\lceil\log_2 m\rceil\).
For any common dimension lower bound \(t\) for these components,
\begin{equation}\label{eq:v2}
 \vv(\N)\ge2d+\binom t2-\vv(2mc)
 \ge d-1+\binom t2 ,
\end{equation}
since \(\vv(q-2^i)=i\) for \(i<d\) and \(mc\le q\).

\begin{cor}\label{cor:short}
For \(d\ge2\), every term of \eqref{eq:lift} is divisible by
\(2^{q+d+1}(q-1)\).
\end{cor}
\begin{proof}
If \(k\ge2\), add \(q+k\) to the lower bound \(d-1\).
If \(k=1\), the component uses every row, so \(t=d\).
Now \eqref{eq:v2} gives exponent at least \(q+d+\binom d2\)
after lifting. Both cases retain the odd factor \(q-1\).
\end{proof}

\caseof{Connected 2-plexes in other groups}
For any group \(H\) of even order \(n\), the number of connected
2-plexes in its table is divisible by \(n|\operatorname{Aut}(H)|/2\).
Indeed, on cells \(z=xy\) use
\((x,y,z)\mapsto(a\alpha(x),\alpha(y)b,a\alpha(z)b)\)
for \(a,b\in H\) and \(\alpha\in\operatorname{Aut}(H)\).
Fixing a marked 2-plex fixes every cell, hence every row and column.
The action on marked objects is free, so divide the group order
\(n^2|\operatorname{Aut}(H)|\) by the \(2n\) possible marks.

\pg{Closed blocks and marked cells}\label{sec:power}
The following estimate will give the full power of two in
Theorem~\ref{thm:main}. It also applies to types that have no lifts.
\begin{prp}\label{prp:two}
For every type \(\lambda\) with \(k\) components,
\[
                 k+\vv(\N)\ \ge\ f(d).
\]
\end{prp}
Write \(G\) for the group in \eqref{eq:affine}. Its order has
valuation \(2d+b(d)\). In dimension \(h\), the subgroup of
\(\GL(h,2)\) fixing a \(y\)-space pointwise has order of valuation
\(b(h)-b(y)\), by the ordered-tuple calculation in Lemma~\ref{lem:mark}.

We first isolate parts of the table on which cells can be chosen
independently. A local estimate counts fillings within each part.
A second estimate counts placements of the parts by bounding the
group preserving their arrangement. The same weights occur in both
estimates and cancel in their product.

\subsection{Blocks and closure}
Keep the three roles distinct. A \emph{block} of direction \(W\le V\)
is the triple of label sets
\[
                 (x+W,\ y+W,\ x+y+W).
\]
Its dimension is \(\dim W\). We use \(W_A\) for the direction of
a block \(A\), and write \(V\) also for the full block.
Containment and set operations on labels are role by role.
A cell belongs to a block if all its labels do. Any two labels of
a cell in a block force the third to lie there.

The smallest block containing a nonempty collection of cells is
obtained by taking one as origin and spanning the row and column
differences. More generally, the \emph{hull} of two blocks has
direction generated by their two directions and the differences of
their row and column origins. Indeed, any containing block must
include these vectors in its direction, and they suffice.

A block is \emph{closed} in \(D\) if every cell of \(D\) with a label
in the block belongs to it. It supports a union of whole components,
with every label used twice. In particular a closed block has positive
dimension, since a single cell cannot occur twice. Two closed blocks
sharing a label contain the same two cells carrying it. Their intersection
is therefore a block, with the intersection of their directions,
and is closed. Otherwise they are disjoint in every role. Adjoin the
empty set as a bottom element. The least closed block containing a
cell \(c\) is its \emph{closure}. All cells of its component have the
same closure.

\begin{lem}[Extending a fixed block]\label{lem:grow}
Let a subgroup of \(G\) preserve a set \(X\) of cells with each
label used at most twice in its role. Suppose the subgroup fixes
every label of a block \(Z\). If a cell of \(X\) has a label in \(Z\)
but lies outside \(Z\), a subgroup of index at most two fixes
pointwise a block of dimension \(\dim Z+1\) containing both.
\end{lem}
\begin{proof}
The orbit of the cell has size at most two, by the fixed label.
Take its stabilizer. Using a triple of \(Z\) as origin makes all
three actions linear with the same linear part. Of the three new
coordinates one belongs to \(W_Z\) and the other two represent the
same nonzero coset modulo \(W_Z\). Adjoining one of these to \(W_Z\)
gives the required fixed direction.
\end{proof}

\caseof{Where the argument can stop}
If the extension stops early, the fixed block already contains every
cell incident with any of its labels. The group may still act on the
complement. We account for that action by keeping track of the closed
blocks and counting the ways to fill the regions between them.

\pg{From components to a chain of blocks}\label{sec:layers}
\begin{lem}[Full closure]\label{lem:full}
If the closure of a marked cell in a component \(C\) is \(V\),
then the order of its stabilizer in the group preserving \(D\)
divides \(2^{d-t_C}\).
\end{lem}
\begin{proof}
By Lemma~\ref{lem:mark} the stabilizer fixes the component pointwise,
hence also its hull of dimension \(t_C\). Until the block is full it
cannot be closed. Apply Lemma~\ref{lem:grow} with \(X=D\) at each step.
After \(d-t_C\) steps the subgroup fixes every label, hence is trivial.
\end{proof}

\begin{cor}\label{cor:atom}
Let \(\mathcal A\) be a \(G\)-invariant family of 2-plexes of a fixed
type with \(k\) components and no proper nonempty closed block.
Then \(k+\vv(|\mathcal A|)\ge f(d)\).
\end{cor}
\begin{proof}
Choose a half-size \(m\) of multiplicity \(a\) and allow all \(2ma\)
marks in these components. Every such component has
\(t_C\ge\vv(m)\), since \(m\le2^{t_C}\).
By Lemma~\ref{lem:full} each marked orbit has size divisible by
\(2^{2d+b(d)-d+\vv(m)}\). Thus
\[
 \vv(|\mathcal A|)\ge f(d)-1-\vv(a)\ge f(d)-k,
 \qquad 1+\vv(a)\le a\le k .
\]
\end{proof}

\subsection{Regions}
Put \(K_0=\varnothing\). While \(K_i\ne V\), take all closed blocks
minimal among those strictly containing \(K_i\). Call this set
\(\mathcal E_i\) and let \(K_{i+1}\) be the least closed block
containing its members. It exists by intersection, and the chain
strictly increases to \(K_{r+1}=V\). These data are canonical under \(G\).

The members of \(\mathcal E_0\) are the \emph{atoms}. They are
pairwise disjoint. For \(i>0\) call the members of \(\mathcal E_i\)
\emph{petals} over the core \(K_i\). Two distinct ones intersect
exactly in \(K_i\), by minimality. For \(E\in\mathcal E_i\) its
\emph{region} consists of the labels in \(E\setminus K_i\).
A cell of \(D\) touching this region lies wholly in it, by closedness of
both blocks. Regions at different levels are disjoint since all
earlier regions lie in \(K_i\).

The \emph{skeleton} \(\sigma\) records the chain, its sets
\(\mathcal E_i\), the multiset of component sizes in each region,
and every cell outside the regions, called a \emph{free cell}.
A free cell is recorded with all three labels. The skeleton omits
the cells inside the regions.

\caseof{Example}
In dimension three a closed line uses two labels per role and
supports one intercalate. If the remaining twelve cells are connected,
the line is the only atom, and the full table is the only petal.
Section~\ref{sec:checks} counts the fillings of this petal.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small\sffamily}]
\foreach \name/\yy in {Rows/1.25,Columns/.625,Symbols/0}{
 \node[anchor=east,text=ink] at (-.18,\yy){\name};
 \foreach \xx in {0,1}{
  \filldraw[fill=copper!12,draw=copper] (\xx,\yy) rectangle ++(.95,.5);
  \node[text=ink] at (\xx+.475,\yy+.25){\xx};}
 \foreach \xx in {2,3,...,7}{
  \filldraw[fill=teal!9,draw=teal] (\xx+.25,\yy) rectangle ++(.95,.5);
  \node[text=ink] at (\xx+.725,\yy+.25){\xx};}}
\node[text=copper] at (.975,2.1){\(K_1\)};
\node[text=teal] at (5.225,2.1){\(K_2\setminus K_1\)};
\end{tikzpicture}

\small\textbf{Figure 2.} In coordinates with \(K_1\) on the line
\(\{0,1\}\), the atom uses four cells and the outer region uses twelve.
The petal \(K_2\) includes the core.
\end{center}

\pg{Why the fillings are independent}\label{sec:refill}
For \(E\in\mathcal E_i\) a filling \(X_E\) uses only labels of
its region, each twice in its role, with the prescribed component
sizes. Let \(B\) denote the three label sets of any nonempty union
of its components. We require
\begin{equation}\label{eq:test}
 \text{if } K_j\cup B \text{ is a block for } 0\le j\le i,
 \quad\text{then } j=i \text{ and } K_i\cup B=E .
\end{equation}
For an atom this means that it has no proper nonempty closed block.
For a petal, the test uses only the given flag and the local filling.

The original filling passes. Indeed, \(K_j\cup B\), when a block,
is closed, since all its labels are exhausted by the cells in
\(K_j\) and the chosen components. For \(j=i\) use minimality of
\(E\). For \(j<i\) this block would have to contain a member of
\(\mathcal E_j\). That member lies in \(K_{j+1}\subseteq K_i\)
and strictly contains \(K_j\), whereas the intersection of
\(K_j\cup B\) with \(K_i\) is just \(K_j\).

\begin{lem}[Independent fillings]\label{lem:refill}
The 2-plexes with skeleton \(\sigma\) correspond bijectively to
independent choices of fillings satisfying \eqref{eq:test}.
\end{lem}
\begin{proof}
Make these choices and retain all free cells. The result \(D'\)
is a 2-plex with unchanged type. The recorded \(K_i\) and \(E\)'s
remain closed, since each region is wholly inside or wholly outside
any one of them, and no free cell has changed. Components cannot cross between regions.

Fix \(j\). We prove that every block \(F\) closed in \(D'\) strictly
above \(K_j\) contains some member of \(\mathcal E_j\). Induct on
the least \(l\ge j\) for which \(F\subseteq K_{l+1}\).
If \(F\cap K_l\) strictly contains \(K_j\), apply the assertion
to that intersection at a smaller level. Otherwise
\(F\cap K_l=K_j\), also covering the base case \(l=j\).

If \(F\) meets the region of \(E\in\mathcal E_l\), then
\(F\cap E\) is a block. Its labels consist of \(K_j\) together with
the labels of a nonempty union of components of \(X_E\), since
the intersection is closed in \(D'\). By \eqref{eq:test} we have
\(l=j\) and \(E\subseteq F\). If \(F\) meets no such region, all
its labels outside \(K_j\) are used by free cells. Thus \(F\) was
closed in \(D\) as well, and the assertion follows there.

Consequently the minimal extensions of \(K_j\) are exactly the
recorded ones. Their least closed upper bound in \(D'\) lies in
\(K_{j+1}\). It contains all the extensions, and its other labels
are used only by free cells. It was therefore closed in \(D\), so
equals \(K_{j+1}\). This recovers the entire skeleton. Restriction
to the regions recovers the unique choices.
\end{proof}

Let \(J_E\) count the allowed fillings and \(k_E\) their components.
The number of objects with skeleton in the orbit of \(\sigma\) is
\begin{equation}\label{eq:product}
                         |G\sigma|\prod_{i=0}^r\prod_{E\in\mathcal E_i}J_E.
\end{equation}
The group transports fillings bijectively between skeletons in an orbit.
The type is determined by the recorded multisets together with the
components formed by the free cells.

\caseof{Why all earlier cores matter}
Suppose \(K_1\subsetneq K_2\subsetneq V\). A collection of components
outside \(K_2\) might form a block together with \(K_1\), introducing
a new minimal extension of \(K_1\). Checking only for a disjoint
block or an extension of \(K_2\) would miss it.
Section~\ref{sec:checks} gives a concrete example.

\pg{The local divisibility estimate}\label{sec:local}
Write \(e=\dim E\) and set
\[
 w(E)=
 \begin{cases}
 f(e),&E\in\mathcal E_0,\\
 b(e)-b(\kappa)-(e-\kappa)+1,&
 E\in\mathcal E_i,\ i>0,\ \kappa=\dim K_i .
 \end{cases}
\]
In the second case \(\kappa\ge1\), so \(w(E)\ge1\).
\begin{lem}\label{lem:local}
Every region satisfies \(k_E+\vv(J_E)\ge w(E)\).
\end{lem}
\begin{proof}
For an atom use Corollary~\ref{cor:atom} in dimension \(e\).
For a petal put \(K=K_i\), \(\kappa_1=\dim K_1\), and identify
\(E\) with the full table on \(W_E\) by choosing a triple in
\(K_1\) as origin. The group \(H\) of maps of the form
\eqref{eq:affine} on \(E\) preserving \(K_1,\ldots,K_i\) acts on
the allowed fillings by \eqref{eq:test}. Its translations are two
arbitrary vectors in \(W_{K_1}\). In a basis adapted to the flag,
the linear parts contain the upper unitriangular group, whose
order \(2^{b(e)}\) accounts for the whole 2-part of \(\GL(e,2)\).
Thus \(\vv(|H|)=2\kappa_1+b(e)\).

Choose a half-size \(m\) of multiplicity \(a\) and mark any of
the \(2ma\) corresponding cells. Let \(Q\) stabilize a marked
filling. As in Lemma~\ref{lem:mark}, it fixes the hull of the
marked component pointwise. Write \(t\) for its dimension.
If \(m=2^t\), the component would exhaust that block in all
three roles, violating \eqref{eq:test} with \(j=0\).
Thus \(t\ge1+\vv(m)\).

\caseof{Reaching the core}
Starting at this hull, apply Lemma~\ref{lem:grow} to \(X_E\)
until a block \(Z\) shares a label with \(K\). This must happen.
Otherwise a terminal block would be disjoint from \(K\) and
exhausted by components of \(X_E\), again violating the test
with \(j=0\). After \(s\) steps the index divides \(2^s\)
and \(\dim Z=t+s\).

\caseof{Fixing the core}
Put \(y=\dim(W_Z\cap W_K)\). On \(K\) the remaining subgroup
has linear parts fixing this intersection pointwise, contributing
at most \(b(\kappa)-b(y)\) to the valuation. In the induced group on \(K\),
the kernel of the map to linear parts consists of translations.
The shared label forces one of the two translations or their sum
to vanish. Both belong to \(W_{K_1}\), leaving at most
\(2^{\kappa_1}\) choices. Thus the image on \(K\) has order of
valuation at most \(\kappa_1+b(\kappa)-b(y)\). Pass to the kernel
of the entire action on \(K\).

This kernel fixes the hull of \(Z\) and \(K\), of dimension at least
\(t+s+\kappa-y\). Now \eqref{eq:test} with \(j=i\) ensures that
successive extensions reach \(E\), since the hull contains \(K\)
and a marked cell. Using \(y-b(y)\le1\) gives
\[
 \vv(|Q|)\le s+\kappa_1+b(\kappa)-b(y)+e-(t+s+\kappa-y)
 \le e-t-\kappa+\kappa_1+b(\kappa)+1 .
\]
Using \(t\ge1+\vv(m)\), each marked orbit has size of valuation
at least \(\kappa_1+b(e)-b(\kappa)-(e-\kappa)+\vv(m)\).
Sum the sizes to obtain \(2maJ_E\) and subtract \(\vv(2ma)\).
Since \(k_E\ge1+\vv(a)\), this gives
\[
 k_E+\vv(J_E)\ge b(e)-b(\kappa)-(e-\kappa)+\kappa_1\ge w(E).
 \qedhere
\]
\end{proof}

\pg{The symmetries of the skeleton}\label{sec:global}
\begin{lem}\label{lem:global}
For \(H=\operatorname{Stab}_G(\sigma)\) we have
\(\vv(|H|)\le d+\sum_{i,E}w(E)\).
\end{lem}
\begin{proof}
Let \(n_i=|\mathcal E_i|\). Pass first to the kernel of the
action on the sets \(\mathcal E_i\). The quotient of \(H\) embeds in
\(\prod_i\mathrm{Sym}(\mathcal E_i)\). The valuation of the index
is at most \(\sum_i\vv(n_i!)\le\sum_i(n_i-1)\), by counting multiples
of \(2,4,\ldots\) in each factorial.
We now fix the blocks pointwise, calling the valuation of each
successive index its cost. If two blocks are fixed pointwise,
so is their hull, by the common linear part in \eqref{eq:affine}.

\caseof{Atoms}
Fix one atom of dimension \(e\) pointwise. Its cost is at most
\(2e+b(e)=e+w(E)\), by restricting the action to it. Write \(Z\)
for the fixed block so obtained. Adjoin the other atoms in any order,
each time replacing \(Z\) by the hull. For the next atom \(E\) put
\(y=\dim(W_Z\cap W_E)\). In \(V/(W_Z+W_E)\), let \(h\) be the
rank of the two differences of row and column origins. The dimension
increases by \(e-y+h\).

On \(E\), linear parts fix the intersection of directions pointwise.
Translations in the induced group contribute at most \(he\) to the valuation.
Indeed, for \(h=0\) both row and column cosets meet those of \(Z\),
so both translations vanish. For \(h=1\), one of the two differences
or their sum vanishes in the quotient, giving a shared label in at
least one role and at most \(2^e\) translations. For \(h=2\) use
all \(2^{2e}\) choices. Thus the cost satisfies
\[
 b(e)-b(y)+he\le (e-y+h)+w(E)-1,
\]
since \(y-b(y)\le1\), \(h\le2\) and \(e\ge1\). This includes
atoms already contained in \(Z\).

\caseof{Petals}
At level \(i>0\) start with \(Z=K_i\), already fixed pointwise.
Each petal \(E\) can be adjoined in turn with \(h=0\) and
\(y\ge\kappa=\dim K_i\ge1\). Its cost is at most
\[
 b(e)-b(y)\le(e-y)+w(E)-1,
\]
since \(b(y)-b(\kappa)\ge y-\kappa\).

\caseof{Completing each level}
Once all members of a level lie in \(Z\subseteq K_{i+1}\), a proper
inclusion means \(Z\) is not closed, by minimality of \(K_{i+1}\).
A cell witnessing this lies in \(K_{i+1}\) and must be free, since
all regions up to this level lie in \(Z\). Apply Lemma~\ref{lem:grow}
to the recorded set of free cells, at cost at most one per extra
dimension, until \(Z=K_{i+1}\). This also completes the atom level.

At \(V\) the remaining group is trivial. Dimension increases total
\(d\). Every member except the first atom saves one, so
\[
 \vv(|H|)\le\sum_i(n_i-1)+d+\sum_{i,E}w(E)-\Big(\sum_i n_i-1\Big)
 \le d+\sum_{i,E}w(E).
 \qedhere
\]
\end{proof}
\begin{proof}[Proof of Proposition~\ref{prp:two}]
By Lemma~\ref{lem:global}, \(\vv(|G\sigma|)\ge f(d)-\sum_{i,E}w(E)\).
Apply Lemma~\ref{lem:local} in \eqref{eq:product} and use
\(\sum_{i,E}k_E\le k\). Each orbit contribution multiplied by
\(2^k\) is divisible by \(2^{f(d)}\). Sum over skeleton orbits of the type.
\end{proof}

\pg{Odd divisors and fixed labels}\label{sec:odd}
The order-32 example suggests a further question. The scalar action
on \(V=\F_2^4\) gives a factor 15. The nonzero entries in the last
column of DJWW's Table~1 have greatest common divisor \(2^{31}\cdot45\).
Where does the extra factor of three come from?

\subsection{Separation by stabilizers}
For any label set \(S\subseteq V\), a \emph{configuration on \(S\)}
is a set of triples \(x+y=z\) in \(S^3\) using each member of \(S\)
twice in each role. We use the same graph and type conventions.
An admissible configuration requires \(|S|\) even, since its component
half-sizes are even and sum to \(|S|\). The empty configuration is allowed.

\begin{lem}[Separation]\label{lem:separate}
If an odd-order group \(L\) of linear maps preserves a configuration,
then the three labels of any cell have identical stabilizers in \(L\).
Each class of labels with the same stabilizer supports a union of
whole components.
\end{lem}
\begin{proof}
An element fixing a row label permutes the two cells in that row.
Its odd order forces it to fix both, hence their column and symbol
labels. Apply the same argument in the other roles. Neighbours share
a label, so the equality propagates to the entire component.
\end{proof}

In particular the labels fixed by the whole group support their
own configuration. For abelian \(L\) all stabilizer classes are
\(L\)-invariant. On invariant unions of disjoint classes we may count
independently and sum over distributions of the prescribed multiset
of component sizes.

\subsection{Two independent rotations at order 32}
Split \(V=F\oplus W\) into two binary planes. Rotate each plane
independently by a linear map cycling its three nonzero vectors.
This gives a group \(C_3^2\). An element rotating both planes fixes
only zero. Lemma~\ref{lem:separate} excludes an invariant
configuration on \(V\), since a singleton cannot support a 2-plex.

Consider configurations fixed by a rotation of \(W\) alone.
They split over \(F\) and \(V\setminus F\).
On the first region a rotation of \(F\) has only zero fixed.
On the second it fixes the three nonzero vectors of \(W\).
Both fixed label sets have odd size, so neither region admits a
rotation-invariant admissible configuration. We may rotate the
\(F\) coordinates independently in each region while retaining
invariance under the rotation of \(W\).
The fixed count is therefore a multiple of \(3\cdot3\) for each
admissible type. The same holds with the planes exchanged.
The two fixed families are disjoint and all remaining orbits have
size nine. This proves \(9\mid\N\). Together with \(15\mid\N\)
it gives \(45\mid\N\).

As a check, rotating \(W\) alone fixes 49,248 configurations.
The 36,864 admissible ones comprise 35,712 of type \(\{8,24\}\)
and 1,152 of type \(\{8,8,8,8\}\).

\subsection{The general statement}
\begin{prp}\label{prp:odd}
For every \(e\mid d\) and every admissible type \(\lambda\),
\[
                         (2^e-1)^{d/e}\mid\N.
\]
\end{prp}
We prove this one prime power at a time. The auxiliary argument
below supplies a separate factor for each summand of dimension \(e\).

\pg{Counting configurations on the moving labels}\label{sec:proof}
Fix \(e\mid d\) and a prime power \(\ell^w\) exactly dividing \(2^e-1\).
The case \(e=1\) is vacuous. Write \(R\) for the subgroup of
order \(\ell^w\) in \(\F_{2^e}^{\times}\). On a sum of \(r\)
copies of \(\F_{2^e}\), let \(P_r=R^r\) multiply the coordinates
independently. Write \(Q_r=P_r[\ell]\simeq\F_\ell^r\) for the
subgroup killed by \(\ell\). A subgroup has \emph{full support} if
it projects nontrivially to each coordinate.

\begin{lem}\label{lem:outside}
Let \(F\ne0\) be a binary space of dimension divisible by \(e\),
\(B=\F_{2^e}^{\,r}\), \(r\ge1\), and \(S=(F\oplus B)\setminus F\).
Let \(P_r\) act trivially on \(F\). For any full-support subgroup
\(L\le Q_r\), the number of \(L\)-invariant configurations on \(S\)
of any prescribed admissible type is divisible by \(\ell^{wr}\).
\end{lem}
\begin{proof}
Induct on \(r\). At each \(r\) treat ranks at least two first.

\caseof{Rank at least two}
Group the coordinate maps \(L\to R[\ell]\) according to their
kernels. These kernels have index \(\ell\) and trivial intersection,
so there are at least two classes. For a class \(I\) write \(K_I\)
for its kernel and \(B_I\) for its coordinate subspace. Exactly the
labels in \((F\oplus B_I)\setminus F\) have stabilizer \(K_I\).
Indeed, a vector using coordinates from different classes has
stabilizer contained in the intersection of two distinct hyperplanes.

By Lemma~\ref{lem:separate} these regions and the remaining labels
can be filled independently. On region \(I\) the image of \(L\)
has full support on \(|I|<r\) coordinates. Induction gives a factor
\(\ell^{w|I|}\) there. Multiply over the classes and sum over the
possible type distributions. The remaining labels contribute an
integer factor. In particular, the factors from the coordinate
classes alone supply
\[
              \prod_I \ell^{w|I|}=\ell^{wr}.
\]

\caseof{Rank one}
Within the \(L\)-fixed family, objects with a larger stabilizer in
\(Q_r\) form a union of fixed sets of larger subgroups containing
\(L\). Their intersections are fixed sets of the generated subgroups.
The preceding case and inclusion-exclusion give the desired divisor
for this union.

For the objects with stabilizer exactly \(L\) in \(Q_r\), let another
copy of \(R\) multiply all \(e\)-dimensional coordinates of \(F\) by
the same scalar. The abelian group \(P_r\times R\) preserves the family.
We claim that each stabilizer in this group projects injectively to
the first coordinate of \(P_r\).

Indeed, suppose \((g,h)\) stabilizes an object and \(g_1=1\).
If \(h\ne1\), the fixed labels in \(S\) are \(U\setminus\{0\}\)
for a nonzero subspace \(U\) of \(B\) containing the first coordinate
space. Their odd cardinality contradicts Lemma~\ref{lem:separate}.
If \(h=1\) and \(g\ne1\), a power of \(g\) of order \(\ell\) belongs
to \(L\) and has first coordinate one. This contradicts rank one
and full support. Thus the stabilizer \(J\) has order dividing
\(\ell^w\). The orbit size satisfies
\[
 \frac{|P_r\times R|}{|J|}
 =\ell^{wr}\frac{\ell^w}{|J|}\ \in\ \ell^{wr}\mathbb Z .
\]
This also proves the base case \(r=1\).
\end{proof}

\pg{Completion and comparison}\label{sec:comparison}
\begin{proof}[Proof of Proposition~\ref{prp:odd}]
Induct on \(a=d/e\) and use \(P_a\) on \(V=\F_{2^e}^a\).
Objects with trivial stabilizer have orbit size \(\ell^{wa}\).
Every nontrivial stabilizer meets \(Q_a\) nontrivially, since it
contains an element of order \(\ell\). By inclusion-exclusion it
suffices to treat the fixed set of each nonzero \(L\le Q_a\).

Let \(B\) be the sum of the \(r\) coordinates on which \(L\) acts
nontrivially, and \(F\) the sum of the others. If \(r=a\), only
zero is fixed, which is impossible by Lemma~\ref{lem:separate}.
This includes the base case \(a=1\).
Otherwise the configurations split over \(F\) and its complement.
For each type distribution the first count supplies \(\ell^{w(a-r)}\)
by induction and the second supplies \(\ell^{wr}\) by
Lemma~\ref{lem:outside}. This proves the assertion for each prime
power exactly dividing \(2^e-1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the least common multiple over \(e\mid d\) in
Proposition~\ref{prp:odd}. It is odd, so it combines with the power
of two in Proposition~\ref{prp:two} for each term of \eqref{eq:lift}.
\end{proof}

\subsection*{The limiting type at order 32}
Here \(O_4=\lcm(1,9,15)=45\) and \(E_4=26\).
The divisor \(2^{26}\cdot45\) is 192 times the one in
DJWW's Corollary~8.3. The 21 nonzero terms in \cite[Table~1]{djww}
have gcd \(2^{31}\cdot45\). Exactly one has valuation 31, the type
consisting of eight components of size four. We count this type directly.

A component of size four has two rows, two columns and two symbols.
It fills a \(2\times2\) subsquare, called an \emph{intercalate}.
The two symbols on each diagonal coincide, so the row and column
pairs have the same nonzero difference \(u\). The three label sets are
\[
 \{x,x+u\},\qquad\{y,y+u\},\qquad\{x+y,x+y+u\}.
\]
Conversely these pairs specify one intercalate. There are
\(15\cdot8^2=960\) choices. The required 2-plexes correspond bijectively
to exact covers of the 48 labels in the three roles by such blocks.

The \(15\cdot8=120\) blocks through row zero are equivalent under
changes of basis and simultaneous translations of columns and symbols.
For each initial block, take the least uncovered row at each step
and try every compatible block containing it. Each cover occurs once,
since just one of its blocks covers that row. The search gives
2,928 completions for each initial block, so
\[
  N_{\{4,4,4,4,4,4,4,4\}}=120\cdot2928=351360,\qquad
  2^{24}\cdot351360=2^{31}\cdot45\cdot61.
\]
The other 20 counts come from DJWW. The general bound leaves a
factor \(2^5\) unexplained at order 32.

\subsection*{Scope of the exponent}
For order \(n=2^{d+1}\), our guarantee is
\[
 E_d=\frac{n}{2}+\frac{\log_2 n\,(\log_2 n-1)}{2}.
\]
The proposed exponent \(n-1\) in \cite[\S3]{mmw} agrees with this for
\(n=4,8\) and exceeds it for \(n\ge16\). Indeed,
\(2^d-1-f(d)\) is one at \(d=3\) and increases by \(2^d-d-1\)
when \(d\) increases by one. The result here concerns elementary abelian groups and leaves
the question for arbitrary 2-groups unresolved.

\pg{Checks and version comparison}\label{sec:checks}
\begin{center}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
Order \(2q\)&4&8&16&32&64&128&256&512\\
\midrule
DJWW exponent \(q+d\)&3&6&11&20&37&70&135&264\\
Version 1 exponent&3&7&14&26&47&85&155&290\\
Theorem~\ref{thm:main} exponent \(E_d\)&3&7&14&26&47&85&156&292\\
Odd divisor \(O_d\)&1&3&7&45&31&1323&127&34425\\
\bottomrule
\end{tabular*}
\end{center}
The \href{https://hexagonmath.org/2612.10133v1}{first version}
subtracted
\(\max(\{0\}\cup\{p(d-p)-4^p-1:1\le p\le\lfloor(d-2)/2\rfloor\})\)
from \(E_d\), with integral \(p\). This loss is zero through \(d=6\).
Taking \(p=1\) shows that its removal adds at least \(d-6\) powers
of two for \(d\ge7\). The odd divisor is unchanged.

\caseof{Small quotients}
The companion code enumerates all 2-plexes at \(q=2,4,8\).
It identifies closed blocks by testing unions of components for
three compatible affine cosets. For \(q=8\) the 465,976 objects
give 116,494 containing the origin, in 702 linear orbits.
Of these orbits 690 have full closure at the origin. For each,
the stabilizer order divides the power in Lemma~\ref{lem:full}.
The skeletons form four affine orbits with 170 labelled skeletons
in total. Grouping marked orbits by skeleton agrees with
\eqref{eq:product}. In particular the \(112\) choices of a line
for type \(\{4,12\}\) each allow \(80\) connected fillings of the
complement. The other two fillings each have three components
of size four and introduce new atoms.

\caseof{Refilling tests}
In dimension five, identify the quotient by a line with
\(\mathbb F_4^2\). Its five lines over \(\mathbb F_4\) partition
the nonzero vectors. Their inverse images give five petals
over this line. Each of the 80 fillings of each individual region
preserves the skeleton when the other four stay fixed. Another
example has successive core dimensions \(1,3,5\). Merging the four
remaining petals of the first example over the dimension-three
core would violate \eqref{eq:test} at the earlier line. Testing
only disjointness and the current core would miss that violation.
The code also enumerates the flag groups of orders \(96\) and
\(36\,864\) in dimensions three and five, respectively, and checks
the bound on \(\vv(|Q|)\) for 960 and 48 marked fillings.

For all 50 quotient types in DJWW's Table~1 the minimum of
\(k+\vv(\N)\) is 15, compared with \(f(4)=10\). These finite checks
are separate from the proof.

\smallskip\noindent{\small\emph{Provenance.} The closed-block method
originated in the AI-generated working note \emph{A sharper uniform
power of two} (28 December 2026), produced in response to prompts by
Kiwon Choi. This revision develops the proof using the component test
\eqref{eq:test} and a single permutation kernel.}

\end{document}